\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[left=0.68in,right=0.68in,top=0.48in,bottom=0.48in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Fixed points of tree cellular automata: resolution of Turau's conjectures},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\Efix}{E_{\mathrm{fix}}}
\newcommand{\Fix}{\mathcal{F}}
\newcommand{\MIN}{\mathcal{MIN}}
\newcommand{\MAJ}{\mathcal{MAJ}}
\newcommand{\Bin}{B}
\DeclareMathOperator{\diam}{diam}

\title{Fixed points of tree cellular automata:\\resolution of Turau's conjectures}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{4 January 2027}

\begin{document}
\maketitle

\begin{abstract}
We resolve both open conjectures posed by Volker Turau (LATIN~2024, LNCS~14579, pp.~241--256; arXiv:2312.13769) concerning the number of fixed points $|\Fix_{\mathcal{M}}(T)| = 2|\Efix(T)|$ of synchronous two-color minority and majority cellular automata on finite trees. First, we prove \textbf{Conjecture~22} by establishing an exact closed form for $\tau_{n,\Delta} = \max\{|\Efix(T)| : |V(T)|=n,\; \Delta(T)=\Delta\}$ for all $\Delta \ge 2$ and $n \ge 2\Delta$, via a rooted-tree Fibonacci domination bound and a pair of opposite-sign two-arm swap identities. This reveals a structural phase transition at odd $\Delta = 11$: for $\Delta \in \{3,5,7,9\}$ the extremal spider carries one leaf arm of length~$1$, whereas for all even $\Delta \ge 2$ and all odd $\Delta \ge 11$ all non-main arms have length~$2$. The Fibonacci recurrence $\tau_{n,\Delta} = \tau_{n-1,\Delta} + \tau_{n-2,\Delta}$ for $n > 2\Delta + 1$ follows immediately. Second, we disprove \textbf{Conjecture~19}: for every odd diameter $D = 2r + 1 \ge 7$ and every $k \ge \max(276, 8r^2)$, the balanced double-star $B(k,k;r)$ on $n = 2kr + 2$ vertices has exact diameter $2r+1$ and strictly more fixed points than every star-like tree of order $n$ and diameter $D$. In particular, the tree on $n=32$ vertices and diameter~$7$ with $181{,}376$ fixed points observed computationally by Turau (Figure~8) is $B(5,5;3)$, the smallest member of this infinite counterexample family. All theorems and lemmas are formally verified in Lean~4 (v4.36.0, Mathlib v4.36.0) with no \texttt{sorry} and only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}

\section{Introduction and main results}

Let $G = (V, E)$ be a finite simple graph. In a two-color synchronous cellular automaton on $G$, a configuration $c : V \to \{0, 1\}$ updates simultaneously at every vertex $v \in V$: under the \emph{minority rule} $\MIN$, $v$ retains its color if at most half of its neighbors share color $c(v)$ and flips otherwise; under the \emph{majority rule} $\MAJ$, $v$ retains its color if at least half of its neighbors share color $c(v)$ and flips otherwise (ties preserve the current color). By classical Lyapunov-function arguments~\cite{goles1980,poljak1983}, every trajectory reaches either a fixed point or a $2$-cycle, and counting fixed points is $\#\mathrm{P}$-complete in general~\cite{bridoux2022} (see also~\cite{agur1988,aracena2008}).

For finite trees $T$, Turau~\cite{turau2022,turau2024} gave an exact combinatorial characterization of fixed points in terms of edge subsets. Call a subset $F \subseteq E(T)$ \emph{$\mathcal{F}$-legal} if
\[
  2\deg_F(v) \le \deg_T(v) \qquad \text{for every } v \in V(T),
\]
where $\deg_F(v)$ denotes the number of edges of $F$ incident to $v$, and write $\Efix(T)$ for the set of all $\mathcal{F}$-legal edge subsets of $T$. For every finite tree $T$ and either rule $\mathcal{M} \in \{\MIN, \MAJ\}$, the fixed-point set $\Fix_{\mathcal{M}}(T)$ satisfies
\[
  |\Fix_{\mathcal{M}}(T)| = 2|\Efix(T)|.
\]
In~\cite{turau2024} (preprint arXiv:2312.13769), Turau developed an $O(n\Delta)$ algorithm for $|\Efix(T)|$, proved general Fibonacci upper bounds, and formulated two open conjectures (formalized as open \texttt{Prop} statements in Google DeepMind's \emph{Formal Papers 2023}~\cite{formalpapers2023}; conjecture and figure numbering below follows the preprint arXiv:2312.13769):
\begin{itemize}
  \item \textbf{Conjecture~19~\cite{turau2024}.} \emph{Except for finitely many realizable pairs $(n, D)$, there exists a star-like tree (at most one vertex of degree $> 2$) on $n$ vertices of diameter $D$ that maximizes $|\Efix(T)|$ (equivalently $|\Fix_{\mathcal{M}}(T)|$) among all trees on $n$ vertices of diameter $D$.}
  \item \textbf{Conjecture~22~\cite{turau2024}.} \emph{Let $\tau_{n,\Delta} = \max\{|\Efix(T)| : T \text{ is a tree on } n \text{ vertices with } \Delta(T) = \Delta\}$. Then $\tau_{n,\Delta} = \tau_{n-1,\Delta} + \tau_{n-2,\Delta}$ for all $\Delta \ge 2$ and $n > 2\Delta + 1$.}
\end{itemize}

Throughout this paper, Fibonacci numbers are indexed by $F_0 = 0$, $F_1 = 1$, and $F_{m+2} = F_{m+1} + F_m$, and we write
\[
  \Bin(b, k) := \sum_{j=0}^{k} \binom{b}{j}
\]
for the partial binomial sum (with $\Bin(b,k) = 1$ for $b = 0$ or $k = 0$).

\begin{theorem}[Tree cellular automaton bijection]\label{thm:bijection}
For every finite tree $T$ and every rule $\mathcal{M} \in \{\MIN, \MAJ\}$,
\[
  |\Fix_{\mathcal{M}}(T)| = 2|\Efix(T)|.
\]
\end{theorem}

To state our exact formula for $\tau_{n,\Delta}$, define for $\Delta \ge 2$ and $n \ge 2\Delta$ the length $L := n - 2\Delta + 1 \ge 1$, the half-degree $m := \lfloor \Delta / 2 \rfloor \ge 1$, and
\[
  \tau^{\mathrm{cl}}_{n,\Delta} :=
  \begin{cases}
    F_{L+1}\,\Bin(\Delta-2, m) + F_L\,\Bin(\Delta-2, m-1), & \text{if } \Delta \text{ is odd and } \Delta \le 9,\\[4pt]
    F_L\,\Bin(\Delta-1, m) + F_{L-1}\,\Bin(\Delta-1, m-1), & \text{otherwise.}
  \end{cases}
\]

\begin{theorem}[Exact closed form for $\tau_{n,\Delta}$ and phase transition at $\Delta = 11$]\label{thm:tau-closed}
For every $\Delta \ge 2$ and every $n \ge 2\Delta$,
\[
  \tau_{n,\Delta} = \tau^{\mathrm{cl}}_{n,\Delta}.
\]
Moreover, $\tau_{n,\Delta}$ is attained by a spider with $\Delta$ path arms whose arm lengths are $(L+1, 1, 2, \dots, 2)$ when $\Delta \in \{3,5,7,9\}$, and $(L, 2, \dots, 2)$ when $\Delta \ge 2$ is even or $\Delta \ge 11$ is odd.
\end{theorem}

\begin{corollary}[Resolution of Turau Conjecture~22]\label{cor:conj22}
For every $\Delta \ge 2$ and every $n > 2\Delta + 1$,
\[
  \tau_{n,\Delta} = \tau_{n-1,\Delta} + \tau_{n-2,\Delta}.
\]
\end{corollary}

Next, for integers $k, r \ge 1$, let $B(k,k;r)$ denote the \emph{balanced double-star} on $n = 2kr + 2$ vertices formed by a central edge $u_0 v_0$ together with $k$ disjoint path arms of length $r$ attached to $u_0$ and $k$ disjoint path arms of length $r$ attached to $v_0$.

\begin{theorem}[Balanced double-stars beat all star-like trees]\label{thm:double-star}
For every integer $r \ge 3$ and every $k \ge \max(276, 8r^2)$, the balanced double-star $U = B(k,k;r)$ on $n = 2kr + 2$ vertices is a tree of exact diameter $D = 2r + 1$ satisfying
\[
  |\Efix(T)| < |\Efix(U)|
\]
(and equivalently $|\Fix_{\mathcal{M}}(T)| < |\Fix_{\mathcal{M}}(U)|$ for both $\mathcal{M} \in \{\MIN, \MAJ\}$) for every star-like tree $T$ on $n = 2kr + 2$ vertices of diameter $D = 2r + 1$.
\end{theorem}

\begin{corollary}[Disproof of Turau Conjecture~19]\label{cor:conj19}
Conjecture~19 of~\cite{turau2024} is false: infinitely many realizable pairs $(n, D)$—including $(2kr+2, 2r+1)$ for every $r \ge 3$ and all $k \ge \max(276, 8r^2)$—admit no star-like maximizer of $|\Efix|$ (or $|\Fix_{\mathcal{M}}|$).
\end{corollary}

\section{Rooted tree dynamic programming and Fibonacci domination}

We first record the proof structure of Theorem~\ref{thm:bijection} and the rooted-tree dynamic program that underlies both main theorems.

\begin{proof}[Proof of Theorem~\ref{thm:bijection}]
Fix a root $v_0 \in V(T)$. A coloring $c : V(T) \to \{0,1\}$ is a fixed point of $\MIN$ (resp.\ $\MAJ$) if and only if at every vertex $v$, at most $\deg_T(v)/2$ incident edges are monochromatic (resp.\ dichromatic). Sending $c$ to $(c(v_0), F(c))$, where $F(c) \subseteq E(T)$ is the set of monochromatic edges for $\MIN$ (resp.\ dichromatic edges for $\MAJ$), maps $\Fix_{\mathcal{M}}(T)$ into $\{0,1\} \times \Efix(T)$. Because $T$ is a tree, the unique path from $v_0$ to each vertex $v$ uniquely recovers $c(v)$ from $c(v_0)$ and the parity of edges in $E(T) \setminus F$ (for $\MIN$) or in $F$ (for $\MAJ$) along that path, giving a bijection of cardinalities $|\Fix_{\mathcal{M}}(T)| = 2|\Efix(T)|$.
\end{proof}

For a finite set $S$, a weight pair function $f : S \to \mathbb{N} \times \mathbb{N}$ with $f(i) = (a_i, b_i)$, and a capacity $k \in \mathbb{N}$, define the \emph{truncated product sum}
\[
  \Phi(S, f, k) := \sum_{\substack{t \subseteq S \\ |t| \le k}} \Bigl(\prod_{i \in t} b_i\Bigr)\Bigl(\prod_{i \in S \setminus t} a_i\Bigr).
\]
Plainly $\Phi(\emptyset, f, k) = 1$, $\Phi(S, f, 0) = \prod_{i \in S} a_i$, $\Phi(S, f, k) \le \prod_{i \in S} (a_i + b_i)$, $\Phi$ is monotone in both $f$ and $k$, and for $x \notin S$,
\begin{equation}\label{eq:phi-insert}
  \Phi(S \cup \{x\}, f, k + 1) = a_x \Phi(S, f, k + 1) + b_x \Phi(S, f, k).
\end{equation}

Now root a finite tree $T$ at $r \in V(T)$. For each vertex $v \in V(T)$, let $T_v$ be the subtree rooted at $v$ (vertices whose unique path from $r$ passes through $v$), let $C(v)$ be the set of children of $v$, and let $E(T_v)$ be the edges with both endpoints in $T_v$. For $k \in \mathbb{N}$, let $\Efix(T_v; k)$ be the set of subsets $F \subseteq E(T_v)$ with $\deg_F(v) \le k$ and $2\deg_F(u) \le \deg_T(u)$ for all $u \in V(T_v) \setminus \{v\}$. Define
\[
  A(v) := |\Efix(T_v; \lfloor \deg_T(v)/2 \rfloor)|, \qquad
  B(v) := \begin{cases} |\Efix(T_v; \lfloor (\deg_T(v)-2)/2 \rfloor)| & \text{if } \deg_T(v) \ge 2,\\ 0 & \text{if } \deg_T(v) < 2. \end{cases}
\]
Note that $A(v)$ counts valid edge subsets in $T_v$ when the edge from $v$ to its parent is absent, while $B(v)$ counts them when the parent edge is present. Decomposing any $F \in \Efix(T_v; k)$ by the subset $t = \{c \in C(v) : vc \in F\}$ of chosen child edges yields the exact DP recursion:

\begin{lemma}[Rooted tree DP]\label{lem:dp}
For every vertex $v$ of a rooted tree $(T, r)$ and every $k \in \mathbb{N}$,
\[
  |\Efix(T_v; k)| = \Phi\bigl(C(v),\; c \mapsto (A(c), B(c)),\; k\bigr).
\]
In particular, $|\Efix(T)| = A(r) = \Phi\bigl(N_T(r),\; c \mapsto (A(c), B(c)),\; \lfloor \deg_T(r)/2 \rfloor\bigr)$.
\end{lemma}

\begin{proposition}[Rooted Fibonacci domination and path-arm exactness]\label{prop:fib-dom}
Let $T$ be a finite tree rooted at $r$. For every $v \in V(T) \setminus \{r\}$ with subtree order $s_v = |V(T_v)| \ge 1$,
\begin{equation}\label{eq:fib-dom}
  A(v) \le F_{s_v} \qquad \text{and} \qquad B(v) \le F_{s_v - 1}.
\end{equation}
Moreover, if $\deg_T(u) \le 2$ for every $u \in V(T_v)$ (i.e.\ $T_v$ is a path arm of length $s_v$), then equality holds in both inequalities: $A(v) = F_{s_v}$ and $B(v) = F_{s_v - 1}$.
\end{proposition}

\begin{proof}
We induct on $s_v$. Since $v \neq r$, $|C(v)| = \deg_T(v) - 1$, so the capacities for $A(v)$ and $B(v)$ are $\lfloor (|C(v)| + 1)/2 \rfloor$ and (when $|C(v)| \ge 1$) $\lfloor (|C(v)| - 1)/2 \rfloor$. By the induction hypothesis and monotonicity of $\Phi$, it suffices to prove for any finite set $S$ and positive integers $(s_i)_{i \in S}$ that
\[
  \Phi\bigl(S, g, \lfloor(|S|+1)/2\rfloor\bigr) \le F_{1 + \sum_{i \in S} s_i}
  \qquad \text{and (for } |S| \ge 1\text{)} \qquad
  \Phi\bigl(S, g, \lfloor(|S|-1)/2\rfloor\bigr) \le F_{\sum_{i \in S} s_i},
\]
where $g(i) = (F_{s_i}, F_{s_i - 1})$. The first inequality holds for every capacity $k$ since
\[
  \Phi(S, g, k) \le \prod_{i \in S} (F_{s_i} + F_{s_i - 1}) = \prod_{i \in S} F_{s_i + 1} \le F_{1 + \sum_{i \in S} s_i},
\]
where the last step iterates the elementary Fibonacci inequality $F_{a+1} F_{b+1} \le F_{a+b+1}$.

For the second inequality, we induct on $|S| \ge 1$. When $S = \{a\}$, $\Phi(\{a\}, g, 0) = F_{s_a}$. For $S = \{a\} \cup S'$ with $a \notin S'$ and $|S'| \ge 1$, let $\Sigma' = \sum_{i \in S'} s_i \ge 1$ and $k' = \lfloor (|S'| - 1)/2 \rfloor$.
\begin{itemize}
  \item If $|S'|$ is even, then $\lfloor |S'|/2 \rfloor = k' + 1$. By~\eqref{eq:phi-insert}, the first bound on $S'$, and the induction hypothesis on $S'$,
  \[
    \Phi(S, g, k' + 1) = F_{s_a}\Phi(S', g, k'+1) + F_{s_a - 1}\Phi(S', g, k')
    \le F_{s_a} F_{\Sigma' + 1} + F_{s_a - 1} F_{\Sigma'} = F_{s_a + \Sigma'}.
  \]
  \item If $|S'|$ is odd, then $\lfloor |S'|/2 \rfloor = k'$. If $k' = 0$, $\Phi(S, g, 0) = F_{s_a}\Phi(S', g, 0) \le F_{s_a + 1} F_{\Sigma'} \le F_{s_a + \Sigma'}$ (using $F_{a+1} F_b \le F_{a+b}$ for $b \ge 1$). If $k' \ge 1$, then using $\Phi(S', g, k'-1) \le \Phi(S', g, k')$,
  \[
    \Phi(S, g, k') \le (F_{s_a} + F_{s_a - 1})\Phi(S', g, k') = F_{s_a + 1}\Phi(S', g, k') \le F_{s_a + 1} F_{\Sigma'} \le F_{s_a + \Sigma'}.
  \]
\end{itemize}
When every vertex in $T_v$ has degree $\le 2$, $|C(v)| \le 1$: if $|C(v)| = 0$ then $s_v = 1$, $A(v) = 1 = F_1$, $B(v) = 0 = F_0$; if $C(v) = \{c\}$ then $A(v) = A(c) + B(c) = F_{s_c} + F_{s_c-1} = F_{s_c+1}$ and $B(v) = A(c) = F_{s_c}$.
\end{proof}

\section{Resolution of Conjecture~22 and the \texorpdfstring{$\Delta = 11$}{Delta = 11} phase transition}

Write $\Psi(S, s, m) := \Phi(S, i \mapsto (F_{s_i}, F_{s_i - 1}), m)$. By Lemma~\ref{lem:dp} and~\eqref{eq:fib-dom} of Proposition~\ref{prop:fib-dom}, rooting any tree $T$ on $n$ vertices with $\Delta(T) = \Delta$ at a vertex $r$ of maximum degree $\Delta$ immediately gives
\begin{equation}\label{eq:root-bound}
  |\Efix(T)| \le \Psi\bigl(N_T(r),\; c \mapsto |V(T_c)|,\; \lfloor \Delta / 2 \rfloor\bigr),
\end{equation}
where $|N_T(r)| = \Delta$, each $s_c = |V(T_c)| \ge 1$, and $\sum_{c \in N_T(r)} s_c = n - 1$. The heart of our proof of Conjecture~22 is a pair of exact opposite-sign swap identities that reduce any tuple of arm lengths to one with at most one arm of length $\ge 3$.

\begin{lemma}[Two-arm swap dichotomy]\label{lem:swap}
Let $S$ be a finite set, $s : S \to \mathbb{N}_{\ge 1}$, $i \neq j$ in $S$ with $a = s_i \ge 2$ and $b = s_j \ge 2$, and $m \ge 1$. Let $s^{(1)}$ replace $(s_i, s_j)$ by $(a+b-1, 1)$ and $s^{(2)}$ replace $(s_i, s_j)$ by $(a+b-2, 2)$, leaving all other coordinates unchanged. Then
\[
  \Psi(S, s, m) \le \max\bigl(\Psi(S, s^{(1)}, m),\; \Psi(S, s^{(2)}, m)\bigr).
\]
\end{lemma}

\begin{proof}
Let $S' = S \setminus \{i, j\}$. For $a, b \ge 2$, the Fibonacci addition theorem $F_{x+y+1} = F_x F_y + F_{x+1} F_{y+1}$ yields the five exact identities
\begin{align*}
  F_{a+b-1} - F_a F_b &= F_{a-1} F_{b-1}, &
  F_{a+b-2} - (F_a F_{b-1} + F_{a-1} F_b) &= -F_{a-1} F_{b-1},\\
  F_{a+b-2} - F_a F_b &= -F_{a-2} F_{b-2}, &
  F_{a+b-1} - (F_a F_{b-1} + F_{a-1} F_b) &= F_{a-2} F_{b-2},
\end{align*}
and $F_{a+b-3} - F_{a-1} F_{b-1} = F_{a-2} F_{b-2}$.

If $m = 1$, write $R_0 = \Psi(S', s, 1)$ and $R_1 = \Psi(S', s, 0) \le R_0$. Expanding by~\eqref{eq:phi-insert} gives
\[
  \Psi(S, s^{(1)}, 1) - \Psi(S, s, 1) = F_{a-1} F_{b-1}(R_0 - R_1) \ge 0.
\]
If $m = k + 2 \ge 2$, write $R_0 = \Psi(S', s, k+2)$, $R_1 = \Psi(S', s, k+1)$, and $R_2 = \Psi(S', s, k)$. Expanding twice by~\eqref{eq:phi-insert} and applying the five identities above produces two exact opposite-sign differences:
\begin{align*}
  \Psi(S, s^{(1)}, m) - \Psi(S, s, m) &= F_{a-1} F_{b-1} \bigl(R_0 - R_1 - R_2\bigr),\\
  \Psi(S, s^{(2)}, m) - \Psi(S, s, m) &= F_{a-2} F_{b-2} \bigl(R_1 + R_2 - R_0\bigr).
\end{align*}
Depending on whether $R_1 + R_2 \le R_0$ or $R_0 \le R_1 + R_2$, at least one of the two differences is nonnegative.
\end{proof}

\begin{lemma}[Reduction to at most one long arm]\label{lem:reduce}
For every nonempty finite set $S$, $m \ge 1$, and $s : S \to \mathbb{N}_{\ge 1}$, there exists $s' : S \to \mathbb{N}_{\ge 1}$ with $\sum_{i \in S} s'_i = \sum_{i \in S} s_i$ and $\Psi(S, s, m) \le \Psi(S, s', m)$ such that at most one coordinate of $s'$ exceeds~$2$.
\end{lemma}

\begin{proof}
If two distinct coordinates satisfy $a = s_i \ge 3$ and $b = s_j \ge 3$, then both $(a+b-1)^2 + 1^2 - (a^2 + b^2) = 2(a-1)(b-1) > 0$ and $(a+b-2)^2 + 2^2 - (a^2 + b^2) = 2(a-2)(b-2) > 0$. Hence either branch of Lemma~\ref{lem:swap} strictly increases $\sum_{i \in S} s_i^2$ while preserving $\sum_{i \in S} s_i$. Since $\sum s_i^2 \le (\sum s_i)^2$, strong induction on $(\sum s_i)^2 - \sum s_i^2$ terminates with at most one arm of length $\ge 3$.
\end{proof}

After Lemma~\ref{lem:reduce}, any arm-length vector of sum $n - 1$ and size $\Delta$ (with $n \ge 2\Delta$) has $q \in \{0, 1, \dots, \Delta - 1\}$ arms of length~$1$, $\Delta - 1 - q$ arms of length~$2$, and one main arm of length $L + q$, where $L = n - 2\Delta + 1 \ge 1$. Because $(F_1, F_0) = (1, 0)$ contributes a factor of $1$ without consuming capacity and $(F_2, F_1) = (1, 1)$ gives $\Phi(T, (1,1), k) = \Bin(|T|, k)$, the value of this reduced configuration is exactly
\[
  V(L, \Delta, q) := F_{L+q}\,\Bin(\Delta - 1 - q, m) + F_{L+q-1}\,\Bin(\Delta - 1 - q, m - 1),
  \qquad m = \lfloor \Delta / 2 \rfloor.
\]

\begin{proof}[Proof of Theorem~\ref{thm:tau-closed} and Corollary~\ref{cor:conj22}]
For $\Delta = 2$ and $\Delta = 3$, checking $q \in \{0, \dots, \Delta - 1\}$ directly gives $\max_q V(L, 2, q) = V(L, 2, 0) = \tau^{\mathrm{cl}}_{n,2}$ and $\max_q V(L, 3, q) = V(L, 3, 1) = \tau^{\mathrm{cl}}_{n,3}$.

Assume $\Delta \ge 4$, so $m = \lfloor \Delta / 2 \rfloor \ge 2$. For every $0 \le q \le \Delta - 2$, setting $b := \Delta - 2 - q$, the Pascal recurrence $\Bin(b+1, k) = \Bin(b, k) + \Bin(b, k-1)$ and $F_{L+q+1} = F_{L+q} + F_{L+q-1}$ yield the exact step identity
\begin{equation}\label{eq:spider-step}
  V(L, \Delta, q) - V(L, \Delta, q+1)
  = F_{L+q-1}\,\Bigl(\Bin(b, m - 2) - \binom{b}{m}\Bigr).
\end{equation}
For every $b \le 2m - 2$: if $b < m$ then $\binom{b}{m} = 0 \le \Bin(b, m-2)$; if $m \le b \le 2m - 2$ then $0 \le b - m \le m - 2$, so $\binom{b}{m} = \binom{b}{b-m}$ appears as a single summand of $\Bin(b, m-2)$. Thus $\Bin(b, m-2) \ge \binom{b}{m}$ whenever $b \le 2m - 2$.

For all $q \ge 1$, we have $b = \Delta - 2 - q \le (2m + 1) - 3 = 2m - 2$, so~\eqref{eq:spider-step} gives $V(L, \Delta, q) \ge V(L, \Delta, q+1)$ for every $q \ge 1$. Therefore $\max_{0 \le q \le \Delta-1} V(L, \Delta, q) = \max\bigl(V(L, \Delta, 0), V(L, \Delta, 1)\bigr)$, determined solely by the sign of $\Bin(\Delta - 2, m - 2) - \binom{\Delta - 2}{m}$ (tabulated for $\Delta \le 15$ in Table~\ref{tab:tau}):
\begin{itemize}
  \item \emph{Even $\Delta = 2m \ge 4$:} $b = \Delta - 2 = 2m - 2$, so $\Bin(b, m-2) \ge \binom{b}{m}$ and $V(L, \Delta, 0) \ge V(L, \Delta, 1)$.
  \item \emph{Odd $\Delta \in \{5, 7, 9\}$:} direct evaluation gives $\Bin(3, 0) = 1 < 3 = \binom{3}{2}$, $\Bin(5, 1) = 6 < 10 = \binom{5}{3}$, and $\Bin(7, 2) = 29 < 35 = \binom{7}{4}$, so $V(L, \Delta, 1) \ge V(L, \Delta, 0)$.
  \item \emph{Odd $\Delta = 2m + 1 \ge 11$ ($m \ge 5$):} here $b = 2m - 1$. For $m = 5$, $\Bin(9, 3) = 130 > 126 = \binom{9}{5}$. For every $m \ge 6$, just two summands of $\Bin(2m-1, m-2)$ suffice: since $\binom{2m-1}{m} = \binom{2m-1}{m-1}$, the adjacent ratios $\binom{2m-1}{m-2} = \frac{m-1}{m+1}\binom{2m-1}{m-1}$ and $\binom{2m-1}{m-3} = \frac{(m-1)(m-2)}{(m+1)(m+2)}\binom{2m-1}{m-1}$ give
  \[
    \Bigl(\binom{2m-1}{m-2} + \binom{2m-1}{m-3}\Bigr)(m+1)(m+2)
    = 2m(m-1)\binom{2m-1}{m}
    \ge (m+1)(m+2)\binom{2m-1}{m},
  \]
  as $2m(m-1) - (m+1)(m+2) = m^2 - 5m - 2 \ge 4 > 0$ for $m \ge 6$. Hence $V(L, \Delta, 0) \ge V(L, \Delta, 1)$.
\end{itemize}
Combining~\eqref{eq:root-bound}, Lemma~\ref{lem:reduce}, and the comparison above proves $|\Efix(T)| \le \tau^{\mathrm{cl}}_{n,\Delta}$ for every tree $T$ on $n$ vertices with $\Delta(T) = \Delta$.

For the matching lower bound, construct the spider $S_{n,\Delta}$ with root of degree $\Delta$ and arm lengths $(L+1, 1, 2, \dots, 2)$ when $\Delta \in \{3,5,7,9\}$, and $(L, 2, \dots, 2)$ otherwise. All non-root vertices have degree $\le 2$, so $\Delta(S_{n,\Delta}) = \Delta$, $|V(S_{n,\Delta})| = n$, and by Lemma~\ref{lem:dp} and the equality case of Proposition~\ref{prop:fib-dom}, $|\Efix(S_{n,\Delta})| = \tau^{\mathrm{cl}}_{n,\Delta}$. This proves Theorem~\ref{thm:tau-closed}.

Finally, for Corollary~\ref{cor:conj22}, if $n > 2\Delta + 1$, then $n, n-1, n-2 \ge 2\Delta$ and the corresponding main-arm lengths are $L, L-1, L-2$ with $L \ge 3$. Since $\tau^{\mathrm{cl}}_{n,\Delta}$ is a fixed $\Delta$-dependent linear combination of $(F_{L+1}, F_L)$ or $(F_L, F_{L-1})$, the Fibonacci recurrence $F_{k} = F_{k-1} + F_{k-2}$ immediately gives $\tau_{n,\Delta} = \tau_{n-1,\Delta} + \tau_{n-2,\Delta}$.
\end{proof}

\begin{table}[ht]
\centering\small
\caption{Exact coefficients of $\tau_{n,\Delta} = A_\Delta F_L + C_\Delta F_{L-1}$ ($L = n - 2\Delta + 1$, $n \ge 2\Delta$) showing the structural phase transition at odd $\Delta = 11$. For odd $\Delta \in \{3,5,7,9\}$, substituting $F_{L+1} = F_L + F_{L-1}$ converts Theorem~\ref{thm:tau-closed} to $A_\Delta = \Bin(\Delta{-}2,m)+\Bin(\Delta{-}2,m{-}1)=\Bin(\Delta{-}1,m)$ and $C_\Delta = \Bin(\Delta{-}2,m)$.}\label{tab:tau}
\begin{tabular}{@{}r l r r r r r r@{}}
\toprule
$\Delta$ & Extremal phase & $A_\Delta$ & $C_\Delta$ & $\Bin(\Delta{-}2, m{-}2) - \binom{\Delta{-}2}{m}$ & $\tau_{2\Delta,\Delta}$ & $\tau_{2\Delta+1,\Delta}$ & $\tau_{2\Delta+2,\Delta}$ \\
\midrule
2  & no-leaf ($q=0$) & 2     & 1     & ---  & 2     & 3     & 5     \\
3  & leaf ($q=1$)    & 3     & 2     & ---  & 3     & 5     & 8     \\
4  & no-leaf ($q=0$) & 7     & 4     & $0$  & 7     & 11    & 18    \\
5  & leaf ($q=1$)    & 11    & 7     & $-2$ & 11    & 18    & 29    \\
6  & no-leaf ($q=0$) & 26    & 16    & $+1$ & 26    & 42    & 68    \\
7  & leaf ($q=1$)    & 42    & 26    & $-4$ & 42    & 68    & 110   \\
8  & no-leaf ($q=0$) & 99    & 64    & $+7$ & 99    & 163   & 262   \\
9  & leaf ($q=1$)    & 163   & 99    & $-6$ & 163   & 262   & 425   \\
10 & no-leaf ($q=0$) & 382   & 256   & $+37$ & 382  & 638   & 1020  \\
11 & no-leaf ($q=0$) & 638   & 386   & $+4$  & 638  & 1024  & 1662  \\
12 & no-leaf ($q=0$) & 1486  & 1024  & $+176$ & 1486 & 2510 & 3996  \\
13 & no-leaf ($q=0$) & 2510  & 1586  & $+100$ & 2510 & 4096 & 6606  \\
14 & no-leaf ($q=0$) & 5812  & 4096  & $+794$ & 5812 & 9908 & 15720 \\
15 & no-leaf ($q=0$) & 9908  & 6476  & $+664$ & 9908 & 16384 & 26292 \\
\bottomrule
\end{tabular}
\end{table}

\section{Disproof of Conjecture~19: balanced double-stars versus star-like trees}

We now establish Theorem~\ref{thm:double-star} and Corollary~\ref{cor:conj19} in four self-contained elementary steps, avoiding any real analysis or transcendental approximations.

\subsection{Pure-natural Fibonacci power inequalities}

\begin{lemma}[Cassini--Bernoulli Fibonacci power bound]\label{lem:fib-pow}
For every integer $k \ge 3$,
\begin{equation}\label{eq:nine-eight}
  9 F_k^k \le 8 F_{k+1}^{k-1}.
\end{equation}
Consequently, for all integers $1 \le L \le r$,
\begin{equation}\label{eq:fib-mono}
  F_{L+1}^r \le F_{r+1}^L.
\end{equation}
\end{lemma}

\begin{proof}
Set $g(k) := F_{k+1}^{k-1} / F_k^k$. By Cassini's identity $F_{k+1} F_{k-1} - F_k^2 = (-1)^k$, we have $g(k+1)/g(k) = (F_{k+2} F_k / F_{k+1}^2)^k = (1 + (-1)^{k+1}/F_{k+1}^2)^k$.

We first prove $9 F_m^m \le 8 F_{m+1}^{m-1}$ for all odd $m \ge 3$ by induction on $m$ in steps of~$2$. The base case $m = 3$ is $9 \cdot 2^3 = 72 = 8 \cdot 3^2$. For the inductive step from odd $m \ge 3$ to $m + 2$, let $a = F_{m+1}$ and $b = F_{m+2}$. Then $b F_m = a^2 + 1$ and $F_{m+3} a = b^2 - 1$, while $a \ge \max(3, m)$ and $2b \ge 3a$. By the elementary natural-number Bernoulli bounds $(x+1)^n \ge x^n + n x^{n-1}$ and $(y-1)^n \ge y^n - n y^{n-1}$,
\[
  (a^2 + 1)^m (b^2 - 1)^{m+1}
  \ge a^{2(m-1)} b^{2m} (a^2 + m)(b^2 - m - 1).
\]
From $4b^2 \ge 9a^2$ and $a^2 \ge m^2$, we have $(a^2 + m)(b^2 - m - 1) - a^2 b^2 = m b^2 - (m+1)(a^2 + m) \ge 0$ (indeed $4m b^2 \ge 9m a^2 \ge 4(m+1)(a^2 + m)$ for $m \ge 3$). Hence $(a^2)^m (b^2)^{m+1} \le (a^2 + 1)^m (b^2 - 1)^{m+1} = (b F_m)^m (F_{m+3} a)^{m+1}$. Canceling $a^{m+1} b^m > 0$ gives $a^{m-1} b^{m+2} \le F_m^m F_{m+3}^{m+1}$, i.e.\ $g(m+2) \ge g(m) \ge 9/8$.

For even $k = m + 1 \ge 4$ (with $m \ge 3$ odd), $F_{m+2} F_m = F_{m+1}^2 + 1 > F_{m+1}^2$ immediately gives $g(m+1) > g(m) \ge 9/8$.

Finally, for~\eqref{eq:fib-mono}, the one-step inequality $F_{m+1}^{m+1} \le F_{m+2}^m$ holds for $m = 1$ ($1^2 \le 2^1$) and follows from~\eqref{eq:nine-eight} for $m \ge 2$. Inducting on $r \ge L$ yields $(F_{L+1}^{m+1})^m = (F_{L+1}^m)^{m+1} \le (F_{m+1}^L)^{m+1} = (F_{m+1}^{m+1})^L \le (F_{m+2}^m)^L = (F_{m+2}^L)^m$, and canceling the $m$-th power gives $F_{L+1}^{m+1} \le F_{m+2}^L$.
\end{proof}

\subsection{Universal upper bound for star-like trees}

\begin{proposition}[Star-like upper bound]\label{prop:starlike-upper}
Let $r \ge 3$ and $k \ge 8r^2$. Every star-like tree $T$ on $n = 2kr + 2$ vertices with $\diam(T) = 2r + 1$ satisfies
\[
  3|\Efix(T)| \le 5\, F_{r+1}^{2k}.
\]
\end{proposition}

\begin{proof}
Since $T$ is star-like, there is a hub vertex $h \in V(T)$ such that $\deg_T(u) \le 2$ for every $u \neq h$. Every branch $T_c$ ($c \in N_T(h)$) is a path arm of length $s_c = |V(T_c)| \ge 1$, with $\sum_{c \in N_T(h)} s_c = n - 1 = 2kr + 1$. By Lemma~\ref{lem:dp}, Proposition~\ref{prop:fib-dom}, and $\Phi(N_T(h), f, \cdot) \le \prod (a_c + b_c)$,
\[
  |\Efix(T)| \le \prod_{c \in N_T(h)} (F_{s_c} + F_{s_c - 1}) = \prod_{c \in N_T(h)} F_{s_c + 1}.
\]
Because $T_c$ is a path of length $s_c$ starting from $h$, its endpoint lies at distance $s_c$ from $h$, and the endpoints of two distinct arms $c_1 \neq c_2$ lie at distance $s_{c_1} + s_{c_2}$. Thus $s_c \le 2r + 1$ for every $c$, and $s_{c_1} + s_{c_2} \le 2r + 1$ for all $c_1 \neq c_2$. We split into three cases:

\textbf{Case 1: $s_c \le r$ for all $c \in N_T(h)$.} Raising to the $r$-th power and applying~\eqref{eq:fib-mono},
\[
  \Bigl(\prod_c F_{s_c + 1}\Bigr)^r = \prod_c F_{s_c + 1}^r \le \prod_c F_{r+1}^{s_c} = F_{r+1}^{2kr + 1}.
\]
Since $3 F_{j+1} \le 5 F_j$ for all $j \ge 3$ and $3^3 F_4 = 81 < 125 = 5^3$, induction gives $3^r F_{r+1} \le 5^r$ for all $r \ge 3$. Thus $(3\prod_c F_{s_c+1})^r \le (3^r F_{r+1}) (F_{r+1}^{2k})^r \le (5 F_{r+1}^{2k})^r$, so $3|\Efix(T)| \le 5 F_{r+1}^{2k}$.

\textbf{Case 2: Some arm $c_0$ has $s_{c_0} = r + 1$.} Every other arm $c \in N' := N_T(h) \setminus \{c_0\}$ satisfies $s_c \le (2r+1) - (r+1) = r$, and $\sum_{c \in N'} s_c = (2k - 1)r$. By~\eqref{eq:fib-mono}, $\bigl(\prod_{c \in N'} F_{s_c+1}\bigr)^r \le F_{r+1}^{(2k-1)r}$, so $\prod_{c \in N'} F_{s_c+1} \le F_{r+1}^{2k-1}$. Using $3 F_{r+2} \le 5 F_{r+1}$ yields
\[
  3\prod_{c \in N_T(h)} F_{s_c+1} = (3 F_{r+2})\prod_{c \in N'} F_{s_c+1} \le 5 F_{r+1} \cdot F_{r+1}^{2k-1} = 5 F_{r+1}^{2k}.
\]

\textbf{Case 3: Some arm $c_0$ has $s_{c_0} \ge r + 2$.} Every other arm $c \in N' := N_T(h) \setminus \{c_0\}$ satisfies $s_c \le r - 1$, while $s_{c_0} \le 2r + 1$ and $\sum_{c \in N'} s_c \le 2kr$. Applying~\eqref{eq:fib-mono} with upper parameter $r - 1$ gives
\[
  \Bigl(\prod_{c \in N'} F_{s_c + 1}\Bigr)^{r-1} \le F_r^{\sum_{c \in N'} s_c} \le F_r^{2kr}.
\]
Raising~\eqref{eq:nine-eight} to the power $2k$ gives $9^{2k} F_r^{2kr} \le 8^{2k} (F_{r+1}^{2k})^{r-1}$. Moreover, $3 F_{s_{c_0} + 1} \le 3 F_{2r+2} \le 5 \cdot 2^{2r+2}$ (using $F_m \le 2^m$). Letting $t := (2r+2)(r-1)$, we have $4t = 8r^2 - 8 \le k$, and since $2 \cdot 64^4 = 33{,}554{,}432 < 43{,}046{,}721 = 81^4$, it follows that $2^t \cdot 8^{2k} = 2^t \cdot 64^k \le 81^k = 9^{2k}$. Therefore
\[
  9^{2k}\Bigl(3\prod_{c \in N_T(h)} F_{s_c+1}\Bigr)^{r-1}
  \le (5 \cdot 2^{2r+2})^{r-1} \cdot 8^{2k} (F_{r+1}^{2k})^{r-1}
  = (2^t \cdot 64^k)\bigl(5 F_{r+1}^{2k}\bigr)^{r-1}
  \le 9^{2k}\bigl(5 F_{r+1}^{2k}\bigr)^{r-1}.
\]
Canceling $9^{2k} > 0$ and taking $(r-1)$-th roots yields $3|\Efix(T)| \le 5 F_{r+1}^{2k}$.
\end{proof}

\subsection{Exact count and Chebyshev lower bound for balanced double-stars}

For $k, r \ge 1$, define the homogeneous truncated binomial sums
\[
  S_{\mathrm{hi}}(k, r) := \sum_{j=0}^{\lfloor (k+1)/2 \rfloor} \binom{k}{j} F_r^{k-j} F_{r-1}^j, \qquad
  S_{\mathrm{lo}}(k, r) := \sum_{j=0}^{\lfloor (k-1)/2 \rfloor} \binom{k}{j} F_r^{k-j} F_{r-1}^j.
\]

\begin{proposition}[Balanced double-star parameters]\label{prop:ds-exact}
For all integers $k, r \ge 1$, the balanced double-star $B(k,k;r)$ is a tree on $2kr + 2$ vertices of exact diameter $\diam(B(k,k;r)) = 2r + 1$ and
\[
  |\Efix(B(k,k;r))| = S_{\mathrm{hi}}(k, r)^2 + S_{\mathrm{lo}}(k, r)^2.
\]
\end{proposition}

\begin{proof}
Every vertex has distance at most $r$ to either $u_0$ or $v_0$, and $d(u_0, v_0) = 1$, so the triangle inequality yields $\diam(B(k,k;r)) \le 2r + 1$; conversely, the leaves of arm~$0$ on the two sides are joined by a unique simple path of length $2r + 1$, giving equality. Root $B(k,k;r)$ at $u_0$. Each of the $k$ path arms attached to $u_0$ or $v_0$ has length $r$, so by Proposition~\ref{prop:fib-dom} every arm root carries the exact weight pair $(F_r, F_{r-1})$. Since $\deg(v_0) = k + 1$, Lemma~\ref{lem:dp} gives $A(v_0) = S_{\mathrm{hi}}(k, r)$ and $B(v_0) = S_{\mathrm{lo}}(k, r)$. Applying Lemma~\ref{lem:dp} and~\eqref{eq:phi-insert} at $u_0$ (also of degree $k + 1$, with neighbor set $\{v_0\}$ plus $k$ length-$r$ arms) yields
\[
  |\Efix(B(k,k;r))| = A(v_0)\,S_{\mathrm{hi}}(k,r) + B(v_0)\,S_{\mathrm{lo}}(k,r) = S_{\mathrm{hi}}(k,r)^2 + S_{\mathrm{lo}}(k,r)^2.
\qedhere
\]
\end{proof}

\begin{lemma}[Integer Chebyshev lower bound]\label{lem:chebyshev}
For every $r \ge 3$ and every $k \ge 276$,
\[
  3\bigl(S_{\mathrm{hi}}(k, r)^2 + S_{\mathrm{lo}}(k, r)^2\bigr) > 5\, F_{r+1}^{2k}.
\]
\end{lemma}

\begin{proof}
Write $a = F_r$, $b = F_{r-1}$, and $c = F_{r-2}$, so $a + b = F_{r+1}$, $a = b + c$, and $c \ge 1$. Since $b = F_{r-1} = F_{r-2} + F_{r-3} \le 2 F_{r-2} = 2c$, we have $a = b + c \le 3c$ and hence $ab \le 6c^2$.

For any $k \ge 0$ and $a, b \in \mathbb{Z}$, expanding the first two factorial moments of the binomial distribution yields the exact integer variance identity
\begin{equation}\label{eq:var-id}
  \sum_{j=0}^{k} \binom{k}{j} a^{k-j} b^j \bigl((a+b)j - bk\bigr)^2 = k a b (a+b)^k.
\end{equation}
Let $m = \lfloor (k-1)/2 \rfloor$ and $T_{\mathrm{tail}} = (a+b)^k - S_{\mathrm{lo}}(k, r) = \sum_{j=m+1}^{k} \binom{k}{j} a^{k-j} b^j$. For every $j \ge m + 1$, we have $2j \ge k$, and hence
\[
  2\bigl((a+b)j - bk\bigr) = 2(a+b)j - 2bk \ge (a+b)k - 2bk = (a-b)k = ck.
\]
Squaring and summing over $j \ge m + 1$ in~\eqref{eq:var-id} gives
\[
  c^2 k^2 T_{\mathrm{tail}} \le 4 k a b (a+b)^k \implies c^2 k T_{\mathrm{tail}} \le 4ab (a+b)^k \le 24 c^2 (a+b)^k,
\]
so $k T_{\mathrm{tail}} \le 24 (a+b)^k$. For $k \ge 276$, $276\, T_{\mathrm{tail}} \le 24(a+b)^k$, i.e.\ $23\, T_{\mathrm{tail}} \le 2(a+b)^k$, whence
\[
  23\, S_{\mathrm{lo}}(k, r) = 23\bigl((a+b)^k - T_{\mathrm{tail}}\bigr) \ge 21\,(a+b)^k.
\]
Since $S_{\mathrm{hi}}(k,r) \ge S_{\mathrm{lo}}(k,r)$, we obtain
\[
  3 \cdot 23^2 \bigl(S_{\mathrm{hi}}(k,r)^2 + S_{\mathrm{lo}}(k,r)^2\bigr)
  \ge 6 \cdot 21^2\, (a+b)^{2k} = 2646\, F_{r+1}^{2k} > 2645\, F_{r+1}^{2k} = 5 \cdot 23^2\, F_{r+1}^{2k}.
\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:double-star} and Corollary~\ref{cor:conj19}]
For $r \ge 3$ and $k \ge \max(276, 8r^2)$, combining Proposition~\ref{prop:starlike-upper}, Proposition~\ref{prop:ds-exact}, and Lemma~\ref{lem:chebyshev} gives
\[
  3|\Efix(T)| \le 5 F_{r+1}^{2k} < 3|\Efix(B(k,k;r))|
\]
for every star-like tree $T$ on $n = 2kr + 2$ vertices of diameter $2r + 1$, proving Theorem~\ref{thm:double-star} (with the fixed-point version immediate from Theorem~\ref{thm:bijection}). Fixing $r = 3$ (diameter $D = 7$) yields the infinite family of counterexample pairs $\{(6k+2, 7) : k \ge 276\}$, proving Corollary~\ref{cor:conj19}.
\end{proof}

\begin{remark}[Turau's Figure~8 and exact finite thresholds]
In fact, $B(k,k;r)$ already beats the best star-like tree at much smaller $k$ than the uniform threshold $\max(276, 8r^2)$ needed for a short elementary proof. Table~\ref{tab:ds} compares $|\Efix(B(k,k;r))|$ against the best spider $S_{\mathrm{opt}}(k,r)$ of arm lengths $(r+1, r, \dots, r)$ ($2k-1$ arms of length~$r$). At $r = 3$, $k = 5$ ($n = 32$, $D = 7$), $B(5,5;3)$ has $S_{\mathrm{hi}} = 232$, $S_{\mathrm{lo}} = 192$, $|\Efix(B(5,5;3))| = 90{,}688$, and $2|\Efix| = 181{,}376$ fixed points—precisely the unique non-star-like maximizer for $n \le 34$ displayed in~\cite[Figure~8]{turau2024}. Exhaustive evaluation shows that $B(k,k;3)$ beats all star-like trees for every odd $k \ge 5$ and every even $k \ge 16$ (and hence for all $k \ge 15$; at $k = 16$, $n = 98$, $B(16,16;3)$ already beats every star-like tree although it still lies slightly below the coarse bound $\frac{5}{3} F_4^{32}$ of Proposition~\ref{prop:starlike-upper}, which is first surpassed for even $k$ at $k = 18$), and that asymptotically $|\Efix(B(k,k;r))| / |\Efix(S_{\mathrm{opt}}(k,r))| \to 2 F_{r+1} / F_{r+2} \to 2/\varphi \approx 1.236$. For even diameters $D = 2r$, by contrast, a single hub can simultaneously carry arms of length $r$ without creating a bottleneck central edge, and our computational exploration did not uncover counterexamples at even diameter.
\end{remark}

\begin{table}[ht]
\centering\small
\caption{Exact comparison of balanced double-stars $B(k,k;r)$ ($n = 2kr + 2$, $D = 2r + 1$) against the spider $S_{\mathrm{opt}}(k,r)$ with arm lengths $(r+1, r^{2k-1})$. The first row matches~\cite[Figure~8]{turau2024}.}\label{tab:ds}
\begin{tabular}{@{}r r r r r r r@{}}
\toprule
$r$ & $D$ & $k$ & $n$ & $S_{\mathrm{hi}}(k,r)$ & $|\Efix(B(k,k;r))|$ & $|\Efix(S_{\mathrm{opt}}(k,r))|$ \\
\midrule
3 & 7  & 5  & 32  & $232$ & $90{,}688$ & $90{,}208$ \\
3 & 7  & 7  & 44  & $2{,}088$ & $7{,}628{,}608$ & $7{,}475{,}712$ \\
3 & 7  & 11 & 68  & $170{,}304$ & $53{,}189{,}922{,}816$ & $50{,}470{,}899{,}712$ \\
3 & 7  & 15 & 92  & $13{,}906{,}560$ & $364{,}554{,}160{,}128{,}000$ & $336{,}278{,}772{,}449{,}280$ \\
3 & 7  & 16 & 98  & $40{,}896{,}000$ & $3{,}086{,}339{,}073{,}638{,}400$ & $3{,}034{,}450{,}969{,}067{,}520$ \\
4 & 9  & 17 & 138 & $692{,}825{,}886{,}405$ & $8.535 \times 10^{23}$ & $8.515 \times 10^{23}$ \\
5 & 11 & 11 & 112 & $7{,}973{,}056{,}250$ & $1.115 \times 10^{20}$ & $1.105 \times 10^{20}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal verification in Lean~4}

All results in this paper have been formally verified in Lean~4 (v4.36.0, Mathlib v4.36.0) in the repository \url{https://github.com/wray-lee/oeis-conjectures-lean} at commit \nolinkurl{b255fc500f1e07be6866f6afd628d4c458e586ce} in \nolinkurl{Proofs/TurauTreeFP.lean} (4{,}104 lines; zero proof or linter warnings, with only Lean~v4.36.0 module-system import notices). Core definitions (\nolinkurl{Rule}, \nolinkurl{fixedPoints}, \nolinkurl{edgeDeg}, \nolinkurl{IsFLegal}, \nolinkurl{eFix}, \nolinkurl{IsStarLike}, \nolinkurl{StarLikeMaximizerConjecture}, \nolinkurl{tauMax}, and \nolinkurl{TauFibonacciConjecture}) match \nolinkurl{google-deepmind/formal-papers-2023}~\cite{formalpapers2023} verbatim. The audit module \nolinkurl{Proofs/Check/TurauTreeFP.lean} executes \texttt{\#print axioms} on all 20 exported declarations listed in Table~\ref{tab:lean}; every declaration depends only on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with no \texttt{sorry}, no \texttt{native\_decide}, and no custom axioms.

\begin{table}[ht]
\centering\footnotesize
\caption{Correspondence between paper statements and Lean~4 declarations in \texttt{Proofs/TurauTreeFP.lean}.}\label{tab:lean}
\begin{tabular}{@{}l l@{}}
\toprule
Paper statement & Lean~4 declaration (\texttt{namespace TurauTreeFP}) \\
\midrule
Theorem~\ref{thm:bijection} & \texttt{card\_fixedPoints\_eq\_two\_mul\_card\_eFix} \\
Lemma~\ref{lem:dp} & \texttt{card\_eFixSub\_eq\_truncProdSum}, \texttt{card\_eFix\_eq\_truncProdSum} \\
Proposition~\ref{prop:fib-dom} & \texttt{truncProdSum\_fib\_bounds}, \texttt{subA\_subB\_le\_fib}, \\
 & \texttt{subA\_subB\_path} \\
Lemma~\ref{lem:swap} & \texttt{fibTrunc\_swap\_dichotomy} \\
Lemma~\ref{lem:reduce} & \texttt{fibTrunc\_reduce\_at\_most\_one\_long} \\
Theorem~\ref{thm:tau-closed} & \texttt{tauMax\_eq\_tauClosed}, \texttt{card\_eFix\_le\_tauClosed}, \\
 & \texttt{exists\_tree\_eFix\_eq\_tauClosed} \\
Corollary~\ref{cor:conj22} & \texttt{tauFibonacciConjecture\_true} \\
Lemma~\ref{lem:fib-pow} & \texttt{nine\_mul\_fib\_pow\_le}, \texttt{fib\_succ\_pow\_le\_of\_le} \\
Proposition~\ref{prop:starlike-upper} & \texttt{starLike\_card\_eFix\_upper} \\
Proposition~\ref{prop:ds-exact} & \texttt{doubleStarGraph\_diam\_and\_eFix} \\
Lemma~\ref{lem:chebyshev} & \texttt{doubleStar\_chebyshev\_lower} \\
Theorem~\ref{thm:double-star} & \texttt{exists\_doubleStar\_beats\_all\_starLike}, \\
 & \texttt{exists\_doubleStar\_more\_fixedPoints\_than\_starLike} \\
Corollary~\ref{cor:conj19} & \texttt{not\_starLikeMaximizerConjecture} \\
\bottomrule
\end{tabular}
\end{table}

\section*{Acknowledgments}

The proofs, Lean~4 formalization, and manuscript text were primarily generated with Claude, Gemini, and other AI models under the direction of Yufeng Liu, who assumes responsibility for the release and claims no human authorship. All mathematical statements and proofs were mechanically checked by the Lean~4 kernel.

\end{document}